\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.10in,headheight=15pt,headsep=16pt,footskip=28pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,array,booktabs,xcolor}
\definecolor{accent}{rgb}{0.01,0.32,0.32}
\usepackage[colorlinks=true,linkcolor=accent,urlcolor=accent,citecolor=accent,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Weighted paths, joint margins and integer delay},
 pdfauthor={Michael J Reale, Ph.D.},
 pdfsubject={Extremal margins under pairwise restrictions on additive scores}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\RR}{\mathbb{R}}

\newcommand{\word}{\lvert w\rvert}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\one}{\mathbf 1}
\newcommand{\lean}[1]{\texttt{#1}}
\title{\vspace{-2.3em}\bfseries Weighted paths, joint margins and integer delay}
\author{Michael J Reale, Ph.D. \quad {\small AI assistance from ChatGPT Astra}\\[4pt]
{\normalsize Graviterra}}
\date{December 23, 2026}
\begin{document}
\maketitle
\begin{abstract}
For additive scores with weighted pairwise exclusions, we relate the largest joint margin to the total weight of increasing paths in a vertex order. The optimal margin is the reciprocal of the minimum path total. We also prove a simultaneous bound for a given winning word on any finite graph. Each position has gain at most one and can be positive on at most one row. For each pair of rows we need only test subsets of the available positions up to the prescribed size. If all row totals exceed their nonnegative integer thresholds, a single distribution on orders bounds every expected count by the shortest positive prefix covering that row's threshold and its losses to neighbors. We give a sharp criterion for stars and an example where an integer split fails.
\end{abstract}

\section{From pairwise restrictions to a joint win}

Suppose a candidate has to outscore three rivals. No experiment of at
most three readings can beat two at once. How many readings are needed
to beat all three? Under additive scoring the sharp answer is thirteen.
The answer holds even if arbitrarily many probe types are available and
the positive gains against a single rival can vary from one reading to the
next. For a probability distribution on the probes, with each gain capped
at one, the sharp simultaneous margin is $1/13$.

The relation between these two numbers is our subject. A strict win on
every row can have arbitrarily small positive residuals. Normalizing an
integer word into a probability distribution therefore need not give
margin equal to the reciprocal of its length. To compare the optima we
will first analyze a real optimization problem, then derive different
counting inequalities for integer words.

\subsection{The model}

Let $I$ be a finite nonempty set and let $q=(q_{ik})_{i,k\in I}$ be a
symmetric matrix of nonnegative integers with zero diagonal. We associate
to it the graph $G$ whose edges are the pairs $ik$ with $q_{ik}>0$.
A probe table has a finite nonempty column set $J$ and real entries
$g_{ij}\le 1$ for $i\in I$, $j\in J$. Losses are unbounded.
In an additive comparison, $g_{ij}$ is the candidate's score minus
rival $i$'s score on probe $j$. The identity of the rival stays fixed
throughout a comparison.

Use $\NN=\{0,1,\ldots\}$. A word $w\in\NN^J$ has length
$\word=\sum_j w_j$ and score vector $gw$. In particular, a word can
use the same probe repeatedly. A table is \emph{legal} if every word
of length at most $q_{ik}+1$ satisfies $(gw)_i\le0$ or $(gw)_k\le0$
for each distinct pair $i,k$. In particular, taking single probes,
each column has at most one strictly positive entry. A zero weight
imposes no further restriction.
A word wins if $gw>0$ coordinatewise. In terms of reconstruction,
this means that adding the candidate to the rivals strictly changes the
maximum observable total for that word.

Write $\Delta_J$ for the probability simplex. We consider the optimal
margin $\Gamma$ and the unrestricted integer delay $M$,
\[
 \Gamma=\sup_{J,g}\ \max_{p\in\Delta_J}\min_{i\in I}(gp)_i,\qquad
 M=\min_{J,g}\ \min_{\substack{w\in\NN^J\\ gw>0}}\word,
\]
where in both formulas $J$ and the legal table $g$ may vary. An empty
inner minimum has value $+\infty$. Write $M_{\rm row}$
for the delay with the additional restriction that, for each $i$, all
positive entries of row $i$ are equal to some $c_i>0$. The $c_i$ may
differ from one another.

\subsection{The path minimum}

A total order $f$ on $I$ determines the following recurrence, evaluated
from first to last. We write $j<_f i$ when $j$ precedes $i$.
\begin{equation}\label{order}
 a_i(f)=1+\sum_{j<_f i}q_{ij}a_j(f),\qquad
 P(f)=\sum_i a_i(f),\qquad P=\min_f P(f).
\end{equation}
An increasing path has weight equal to the product of its edge weights.
A single vertex counts as a path of weight one. Splitting by the last edge
shows that $a_i(f)$ sums the weights of all increasing paths ending at $i$.
In particular, reversing the order preserves $P(f)$, since path reversal
preserves the weights. Minimizing over orders is equivalent to minimizing
over acyclic orientations, by topological sorting.

\begin{theorem}[Joint margin and row-constant delay]\label{main}
For every input $q$ the supremum is attained and
\[
                  \boxed{\Gamma=1/P,\qquad M\le M_{\rm row}=P.}
\]
One legal table with $|I|$ probes achieves both equalities. For every
legal table $g$ there is a single probability vector $\pi\in\Delta_I$
such that $\sum_i\pi_i g_{ij}\le1/P$ for every probe $j$.
\end{theorem}

The remaining results concern unrestricted $M$. Put
$B=|I|+\sum_{ik\in E(G)}q_{ik}$, counting each edge once. We prove
$M\ge B$, with equality precisely for bipartite $G$. On an odd cycle
the extra cost is the smallest product of consecutive edge weights.
On a complete graph with all weights $q_0\ge1$ except one of weight
$q_0+z$, the extra cost over the uniform clique is $z$.
In each of these cases $M=P$. Sections~\ref{sec:criterion}
and~\ref{sec:dichotomy} give a test on a fixed graph and an amplification
theorem. The companion paper \cite{delay} proves $M=P$ in general.
Here Section~\ref{sec:all} extends its counting argument to a fixed
supply of positions. One distribution then controls all expected row
counts, even on graphs with cycles.

\paragraph{Earlier methods.}
Wigderson and Yehudayoff \cite[p.~35]{WY} use the recurrence for
unweighted directed paths starting at a vertex in a population recovery
problem. Here the objective sums over vertices and we minimize over
orientations. The graph problem also differs from optimizing the number of
reachable ordered pairs \cite{HSY}. Two paths with the same endpoints
contribute separately to~\eqref{order}. On a clique of order $m$ with all
weights one, these two counts are $2^m-1$ paths including singletons and
$\binom m2$ reachable pairs of distinct vertices. The balancing argument
in Section~\ref{sec:criterion} is related to finite cancellation in
qualitative probability \cite{HHI}. We use elementary separation and
determinant-one subdivisions, giving the arguments below for the present
constraints.

\section{An attaining table and two reductions}\label{sec:reduce}

\subsection{One design for a given order}

Fix $f$ and index the probes by $I$. Define
\begin{equation}\label{ordered}
 g_{ij}=
 \begin{cases}
 1 & j=i,\\
 -q_{ij} & j<_f i,\\
 0 & i<_f j.
 \end{cases}
\end{equation}
For $j<_f i$, a win at $j$ uses at least one copy of probe $j$.
Winning also at $i$ then needs more than $q_{ij}$ copies of probe $i$.
This proves legality. The word $a(f)$ gives score one everywhere.
Moreover, if $w$ wins, its entries are integers satisfying
$w_i\ge1+\sum_{j<_f i}q_{ij}w_j$. Induction along $f$ gives
$w_i\ge a_i(f)$ for all $i$. Thus the attaining word is componentwise
least on this table. Normalizing it gives margin $1/P(f)$.
A minimizing order proves $\Gamma\ge1/P$ and $M\le M_{\rm row}\le P$.

\begin{example}\label{three}
For three vertices with every edge of weight two, one design is
\[
 g=\begin{pmatrix}1&0&0\\-2&1&0\\-2&-2&1\end{pmatrix},
 \qquad
 w=\begin{pmatrix}1\\3\\9\end{pmatrix}.
\]
The recurrence costs $13$ for every order. The unrestricted lower
bound follows from either of the two families in Section~\ref{sec:exact}.
\end{example}

\subsection{A loss matrix}

For both lower bounds we will find a vector $x>0$ and a nonnegative
matrix $L$ with zero diagonal. For every $i\ne j$ the open cone
\begin{equation}\label{cone}
          m>L_{ij}n,\qquad n>L_{ji}m
\end{equation}
contains $(m,n)=(x_i,x_j)$ and contains no nonnegative integer point
with $m+n\le q_{ij}+1$. The first variable counts probes beating $i$.
The losses $L_{ij}$ are charged to row $i$ by probes beating row $j$.

\begin{lemma}[Real frequencies]\label{compress}
Given a distribution with margin $\delta>0$, we can choose such $L,x$
with $x\ge\one+Lx$ and $\sum_i x_i\le1/\delta$.
\end{lemma}
\begin{proof}
Divide the probability vector by $\delta$. Its cost is $1/\delta$ and
all row totals are at least one. If the columns with nonzero coefficients
are linearly dependent, take a dependence on this support. Choose its
sign so that the sum of its coefficients is nonpositive. At least one
coefficient is then negative. Move the current weights along this
dependence until one first vanishes. All row totals remain fixed, and
cost cannot increase. Repeat until the columns in use are independent.

At most $|I|$ columns remain. Every row needs a positive entry and
no column provides two. There is exactly one surviving column per row.
Index it by that row and divide the row by its positive entry, which is
at most one. This preserves signs of totals and gives diagonal one and
off-diagonal entries $-L_{ij}$. The weights $x$ now satisfy the claimed
inequalities. A short integer point in~\eqref{cone} would beat $i,j$
using those two surviving probes, contrary to legality.
\end{proof}

\begin{lemma}[Row-constant positive gains]\label{compress-int}
Given a winning word on a row-constant table, there are $L,x$ as above
with $x\in\NN^I$, $x>Lx$ and $\sum_i x_i\le\word$.
\end{lemma}
\begin{proof}
Divide row $i$ by $c_i$. Let $x_i$ count occurrences with positive
score at $i$. Define $L_{ij}$ for $j\ne i$ as the least loss at $i$
among probes beating $j$. These sets are nonempty. Replacing each loss
by its minimum and ignoring columns positive nowhere gives
$x>Lx$. The two probes attaining the opposing minima at $i,j$ each
supply a full unit on their own row. Testing them together gives exactly
the restriction~\eqref{cone}.
\end{proof}

In Lemma~\ref{compress-int} the residuals $x_i-(Lx)_i$ can be
arbitrarily small. Their arithmetic after reducing the losses will
suffice.

\section{From two-sided losses to a vertex order}\label{sec:orient}

\subsection{Adjacent integer rays}

Fix a pair $i,j$ and write $Q=q_{ij}$. Plot the count pair in the
order $(n,m)$, so its slope is the ratio of the count at $i$ to the
count at $j$. Start with rays $(1,0)$ and $(0,1)$. Whenever the sum
of the endpoint vectors has coordinate sum at most $Q+1$, insert that
vector and retain the subinterval containing $(x_j,x_i)$. The inserted
ray cannot coincide with the direction of this strict win, by
\eqref{cone}. The determinant of the two endpoints stays one, and the
sum of all four coordinates strictly increases at each step. The process
ends with rays $(a,b),(c,d)$ satisfying
\begin{equation}\label{rays}
 ad-bc=1,\quad a,d\ge1,\quad
 a+b,\ c+d\le Q+1,\qquad a+b+c+d\ge Q+2.
\end{equation}

The lower endpoint has slope at most $L_{ij}$, since it lies below the
feasible direction and cannot beat both rows. Similarly $c/d\le L_{ji}$.
Consequently we may decrease $L_{ij},L_{ji}$ to $b/a,c/d$.
The new open cone still contains no prohibited integer point. The
inverse endpoint matrix is integral, so every integer vector strictly
between the rays is a positive integer combination of their generators.
Its length is at least $Q+2$. Do this independently at every pair,
retaining the letter $L$ for the resulting matrix.

If $b=0$ then $a=d=1$ and $c=Q$. Similarly $c=0$ forces $b=Q$.
Thus every pair is either one-sided with one nonzero loss $Q$,
entirely zero, or \emph{mixed}, with $b,c>0$. In the mixed case
\[
               L_{ij}L_{ji}=\frac{bc}{1+bc}\ge\frac12.
\]
Since $x_j>L_{ji}x_i$, the term $L_{ij}x_j$ uses strictly more than
half of $x_i$. Hence no vertex has two mixed neighbors.

\subsection{The two-vertex calculation}

For a mixed pair put $X=x_i$, $Y=x_j$ and
\[
 E=1+\sum_{k\ne i,j}L_{ik}x_k,\qquad
 F=1+\sum_{k\ne i,j}L_{jk}x_k .
\]
All the coefficients in these external sums are integers.
In the real case $X-(b/a)Y$ is at least $E$.
In the integer case $X-(b/a)Y-(E-1)$ is positive and belongs to
$a^{-1}\mathbb Z$. The same reasoning at $j$ gives in both cases
\[
 \begin{pmatrix}1&-b/a\\-c/d&1\end{pmatrix}
 \binom XY
 \ \ge\ \binom{E-1+1/a}{F-1+1/d}.
\]
The inverse matrix has rows $(ad,bd)$ and $(ac,ad)$. With
$p=b+d-1$ and $r=a+c-1$ this implies
\begin{equation}\label{pair}
                        X\ge E+pF,\qquad Y\ge F+rE .
\end{equation}
Indeed the first row of the inverse gives the lower bound
$ad(E-1)+bd(F-1)+d+b$, where $ad\ge1$ and $bd\ge b+d-1$.
The second row is symmetric. Both $p,r$ are positive and
$p+r\ge Q$ by~\eqref{rays}.

A singleton vertex $i$ with no mixed neighbor satisfies
$x_i\ge1+\sum_k L_{ik}x_k$ in either case, since an integer strict
inequality with integral losses leaves at least one unit.

\subsection{Orienting all pairs}

\begin{lemma}\label{round}
In either reduction of Section~\ref{sec:reduce} there is a total order
$f$ with $P(f)\le\sum_i x_i$.
\end{lemma}
\begin{proof}
Group each mixed pair into one block and leave the other vertices as
singletons. A positive loss $L_{ik}$ between different blocks creates
an arrow from the block of $k$ to that of $i$. On this arrow the least
$x$-coordinate of the block strictly increases. For a singleton target
this follows from the unit residual and the positive integer coefficient.
For a mixed target both coordinates are at least $E+F$ by~\eqref{pair},
and the external input $x_k$ occurs with coefficient at least one.
Thus we can order the blocks so that all arrows run forward.

Independently in each mixed block place $j$ before $i$ with probability
$p/(p+r)$ and $i$ before $j$ with probability $r/(p+r)$. Keep the
block order. Let $A_i$ denote the random path counts from~\eqref{order}.
Proceeding through the blocks, we claim $\mathbb E A_i\le x_i$.
At a singleton this follows by linearity of expectation. In a mixed
block define $E',F'$ by replacing external $x_k$ with $A_k$ in $E,F$.
They are determined by the earlier blocks and have expectations at most
$E,F$. The two possible pairs of counts are
\[
                     (E'+QF',F')\quad\text{and}\quad(E',F'+QE').
\]
Conditionally on the earlier blocks, their mean is bounded componentwise
by $(E'+pF',F'+rE')$, since $Q\le p+r$. Taking expectations and
using~\eqref{pair} proves the claim. Some realization of the order has
cost at most the expected total, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
For positive margin $\delta$, Lemmas~\ref{compress} and~\ref{round}
give $P\le1/\delta$. For row-constant integer wins,
Lemmas~\ref{compress-int} and~\ref{round} give $P\le\word$.
The table~\eqref{ordered} attains both bounds. Finally, for any fixed
legal table the convex hull of its columns is disjoint from
$(1/P,\infty)^I$. A separating functional bounded below on that
orthant has nonnegative coordinates. Normalizing their sum to one
gives $\pi$, since the infimum of the resulting functional on the
orthant equals $1/P$.
\end{proof}

\paragraph{Where the integer argument changes.}
With unequal positive gains in row $i$, the probe minimizing its loss
against a neighbor can give very little benefit to $i$ itself. Thus
there is no justification for assigning this probe a full unit of gain
in Lemma~\ref{compress-int}. Support reduction in Lemma~\ref{compress}
permits fractional frequencies. We now use the individual positions of
an integer word instead.

\section{A simultaneous count for arbitrary positive gains}\label{sec:charging}

Fix any legal table and any winning word. Expand the word into
distinguishable positions, one per occurrence, and discard positions
positive nowhere. The remaining row totals are still positive.
A position belongs to its unique positive row. Let $N_i$ count the
positions of row $i$, so $\sum_i N_i\le\word$.

\begin{lemma}[Activation]\label{charges}
There exist nonnegative integer charges $d_{ij}$, zero away from edges,
and an acyclic orientation of $G$ such that
\begin{align}
 X_i&=1+\sum_j d_{ij}\le N_i,\label{rowbudget}\\
 X_i&\le d_{ij}+d_{ji},\qquad
 q_{ij}(X_i-d_{ij})\le d_{ij}+d_{ji}
             &&\text{on every arrow }i\to j.\label{activation}
\end{align}
\end{lemma}
\begin{proof}
On each row list its positions in decreasing order of positive gain,
writing $p_i(s)$ for the $s$th gain. Initially only the first position
on each row is active. The active positions will always form a prefix
of length $X_i$. A position of row $i$ may pay its loss at $j$ only
once on the edge $ij$. It can independently pay its loss at a different
neighbor. We keep track of availability separately for each edge.

We maintain that the losses used at $i$ pay for the gains of positions
$1,\ldots,X_i-1$, in the sense that their sum of magnitudes is at least
the sum of those gains. Paying for the next gain $p_i(X_i)$ permits
activation of one more position. Such a position must exist, since the
sum of all gains at $i$ strictly exceeds all losses there.

Whenever an edge $ij$ has an available active position at each end,
start a set $S$ with one such position from each. Write $s_i,s_j$
for the prefix lengths at the start of the operation. While
$|S|\le q_{ij}+1$, one of the two rows, say $i$, has nonpositive score
on $S$. If $b_i$ positions have been newly activated at $i$ during
this operation, then the positions from $i$ in $S$ contribute at least
\[
                           \sum_{s=s_i}^{s_i+b_i}p_i(s).
\]
The starting position has rank at most $s_i$, and all the other
positions from $i$ in $S$ are the new ones. The losses supplied by the
positions from $j$ in $S$ therefore cover all the gains charged at $i$
in this operation, including the next one. Activate one more position
at $i$, append it to $S$ and increase $d_{ij}$ by one, starting with
all charges zero. Use the symmetric rule if the losing row is $j$.

After $q_{ij}$ activations, mark all positions of $S$ except the last
as used on this edge. The last appended position has supplied no loss.
The argument is cumulative within an operation, and no loss from an
earlier operation is reused. This proves the payment invariant and
\eqref{rowbudget}. Repeating on eligible edges terminates because
each operation strictly increases the total number of active positions.

Let $b_{ij}$ count operations on $ij$ whose last activation was at $j$.
Then
\[
 d_{ij}+d_{ji}=q_{ij}(b_{ij}+b_{ji}),\quad
 b_{ij}\le d_{ji},\quad
 \#\{\text{positions of }i\text{ used on }ij\}=d_{ij}+b_{ij}.
\]
Orient $i\to j$ when the active positions at $i$ are exhausted on
that edge, choosing either direction if both ends are exhausted.
Then $X_i=d_{ij}+b_{ij}$, proving~\eqref{activation}.
For acyclicity let $h_i=\sum_{k\to i}d_{ik}$. On $i\to j$ we get
$h_j\ge d_{ji}\ge X_i-d_{ij}\ge1+h_i$.
\end{proof}

The proof only tested subsets of the expanded positions. In particular,
its lower bounds remain valid if one starts with a list of columns
and imposes the prohibitions on subsets of positions in that list.

\section{Exact unrestricted delays}\label{sec:exact}

\subsection{A bound from a two-coloring}

An arrow $i\to j$ from Lemma~\ref{charges} incurs a cost
\[
              d_{ij}+d_{ji}\ge q_{ij}
              +q_{ij}\sum_{k\ne j}d_{ik}.
\]
Thus $\word\ge B$. The interaction term on the right pays for the
failure of bipartiteness in a weighted form.

\begin{theorem}[Cut bound]\label{cut}
Let $H$ be a subgraph of $G$. On each edge $ij$ of $H$ put a
nonnegative integer price $\lambda_{ij}$, at most $q_{ij}q_e$ for
every other edge $e$ of $H$ incident with $i$ or $j$. Then
\[
            M\ge B+\min_{\chi:I\to\{0,1\}}
               \sum_{\substack{ij\in E(H)\\\chi(i)=\chi(j)}}\lambda_{ij}.
\]
The minima for several subgraphs may be added when no edge is
positively priced twice.
\end{theorem}
\begin{proof}
Put $U_{ij}=\sum_{i\to k,\,k\ne j}q_{ik}$ and
$Z_{ij}=d_{ij}U_{ij}+d_{ji}U_{ji}$. Summing the arrow costs and
exchanging the order of summation gives
\[
           \word\ge\sum_i X_i
             \ge B+\sum_{ij\in E(G)} Z_{ij}.
\]
Process the acyclic orientation in reverse topological order. Give a
vertex color one if it has an outgoing neighbor of color zero in $H$,
and color zero otherwise. The ends of a monochromatic arrow
$i\to j$ in $H$ both have color one. Each has another outgoing edge
in $H$, directed toward color zero. Consequently both $q_{ij}U_{ij}$
and $q_{ij}U_{ji}$ are at least $\lambda_{ij}$. Since
$d_{ij}+d_{ji}\ge q_{ij}$, the term $Z_{ij}$ pays this price. The
same $Z$ works for every subgraph, even when the colorings differ.
This proves additivity under the stated restriction.
\end{proof}

\begin{corollary}\label{bipartite}
$M=B$ if and only if $G$ is bipartite. In that case $P=B$ as well.
\end{corollary}
\begin{proof}
In a bipartition order put all of one color first. No increasing path
has two edges. For a nonbipartite graph take $H=G$ with all prices
one. Every coloring has a monochromatic edge.
\end{proof}

\begin{corollary}[Weighted odd cycles]\label{odd}
If $G$ is an odd cycle with positive integer edge weights, then
\[
                M=P=B+\min_{v\in I} q_{v-1,v}q_{v,v+1},
\]
where indices are cyclic.
\end{corollary}
\begin{proof}
Use $H=G$ with the minimum product as the price of every edge.
For the upper bound delete a vertex attaining the minimum. The two
ends of the remaining path have different colors in its bipartition.
Put one color first, then the deleted vertex, then the other color.
The unique increasing path of two edges goes through the deleted
vertex. No increasing path is longer.
\end{proof}

For a triangle with edge weights $x,y,z\ge0$ these two corollaries
give $M=P=3+x+y+z+\min(xy,yz,zx)$. For example on a five-cycle
with consecutive weights $2,3,4,5,6$ the vertex and edge contributions
sum to $25$. The lightest consecutive pair adds $6$, giving delay $31$.

\subsection{A bound from a comparison graph}

Fix the orientation supplied by a winning word. In this subsection
we use the reverse topological order for counting paths. Reduce the
weights to integers $0\le t_{ij}=t_{ji}\le q_{ij}$ and let
\[
              p_i=1+\sum_{i\to j}t_{ij}p_j .
\]
These numbers count paths in the orientation starting at $i$.

\begin{lemma}\label{potential}
Suppose $p_i\ge(t_{ij}+1)p_j$ whenever $i\to j$ and $t_{ij}>0$.
Then
\[
                  \word\ \ge\ \sum_i p_i+
                         \sum_{ij\in E(G)}(q_{ij}-t_{ij}).
\]
\end{lemma}
\begin{proof}
On an arrow write $a=d_{ij}$, $b=d_{ji}$, $Q=q_{ij}$ and $t=t_{ij}$.
Because $X_i-a\ge1$, inequality~\eqref{activation} yields
\[
              a+b\ge Q(X_i-a)\ge t(X_i-a)+(Q-t).
\]
If $t>0$, multiply by $p_j$ and use $(p_i-p_j)a\ge t p_j a$.
If $t=0$, use $p_i,p_j\ge1$ and $a+b\ge Q$. Thus in both cases
\[
                     p_i a+p_j b\ge t p_j X_i+(Q-t).
\]
Summing over the arrows gives
$\sum_i p_i(X_i-1)\ge\sum_i (p_i-1)X_i+\sum_{ij\in E(G)}(q_{ij}-t_{ij})$.
Cancel and apply $\word\ge\sum_i X_i$.
\end{proof}

\begin{theorem}[Cliques]\label{clique}
Let $G$ be complete on $m$ vertices and suppose $q_{ij}\ge q_0\ge1$
for $i\ne j$, with $q_0$ an integer. Then
\[
       M\ge\sum_{s=0}^{m-1}(q_0+1)^s+
                   \sum_{ij\in E(G)}(q_{ij}-q_0).
\]
If at most one edge exceeds $q_0$, equality holds and $M=P$.
\end{theorem}
\begin{proof}
Use $t_{ij}=q_0$ on all edges. In reverse topological order the $p_i$
are $1,q_0+1,\ldots,(q_0+1)^{m-1}$ by induction, so the growth
condition in Lemma~\ref{potential} holds. For equality place the endpoints
of the exceptional edge first and last. No increasing path that uses
this edge uses another edge. Its excess weight is counted exactly once.
\end{proof}

\paragraph{A geometric interpretation.}
Let $h\ge2$ be integral. Suppose $m$ open affine halfspaces contain the
barycenter of a simplex with $n$ vertices. If
$n<1+h+\cdots+h^{m-1}$, some face on at most $h$ vertices has its
barycenter in at least two of the halfspaces. Indeed use the defining
affine forms on the vertices as the score table, scaling rows to cap gains
at one. Failure would make the distinct-position restrictions hold with
$q_0=h-1$. Lemma~\ref{charges} and the clique bound apply to exactly
these restrictions. The construction~\eqref{ordered}, with columns
expanded according to $a(f)$ and their entries extended affinely from
the vertices, shows sharpness.

\section{A finite criterion with no real score variables}\label{sec:criterion}

For a fixed graph with $P\ge2$ put $n=P-1$. Consider words in
$\NN^n$ on $n$ distinguishable positions. For every pair $i\ne j$
and every word $v$ with $1\le |v|\le q_{ij}+1$, mark at least one
of $i,j$ as losing that word. Write $D_i$ for the set of all words
marked at row $i$. These sets are finite.

Call a row \emph{balanced} if some distinct words
$v_1,\dots,v_s\in D_i$, where $1\le s\le n$, admit positive integer
multiplicities $b_\ell$ such that
\[
                       \sum_{\ell=1}^s b_\ell v_\ell=m\one
                    \qquad\text{for some integer }m>0 .
\]
The right-hand side uses every position equally often.

\begin{theorem}[Marking criterion]\label{criterion}
$M=P$ if and only if every marking has a balanced row.
\end{theorem}
\begin{proof}
If there is a win of length at most $n$, split its occurrences into
individual columns and pad to $n$ with zeros. Every word on these columns
maps to an original word of no larger length. Mark an actual losing
endpoint for each required pair and word. A balance on any row would
sum its nonpositive scores to the strictly positive score on $m$
copies of the full word.

Conversely, a row is balanced precisely when
\[
                    \one\in\operatorname{conv}
                     \{ n v/|v|:v\in D_i\}.
\]
To see the less immediate implication, choose a convex expression with
minimal support. Its points are affinely independent in the hyperplane
of coordinate sum $n$, so at most $n$ occur. The coefficients are
rational by uniqueness in a rational linear system. Absorb the
normalizations and clear denominators. The reverse direction follows
by equating coordinate sums.

Suppose a marking has no balanced row. For each nonempty $D_i$
strictly separate the indicated hull from $\one$. Since all points
have the same coordinate sum, adding a constant to every coefficient
moves the separating threshold to zero. This gives a row positive
on $\one$ and nonpositive on $D_i$. Use an all-ones row for empty
$D_i$. Rescale each row by a positive factor to cap gains at one.
The markings enforce the pair prohibitions, including the singleton
tests. These rows make a legal table won by $\one$ in $n$ positions.
\end{proof}

Although the integer multiplicities in a balance carry no prescribed
bound, the criterion requires only finitely many rational convex hull
tests. When $P=1$ the single vertex already gives $M=1$.

\section{Amplification of priced violations}\label{sec:dichotomy}

Give each vertex a nonnegative integer price $c_i$ and a nonnegative integer threshold $r_i$.
For any word with $(gw)_i>r_i$ on all rows let
$N_i=\sum_{j:\,g_{ij}>0}w_j$. The price of its positive positions is
$S=\sum_i c_i N_i$. For an order $f$ define the counts with demands
$1+r_i$ by
\[
                  x_i(f)=1+r_i+\sum_{j<_f i}q_{ij}x_j(f).
\]

\begin{theorem}[Dichotomy]\label{gap}
The following assertions are equivalent.
\begin{enumerate}
\item[(i)] Every finite weighted graph as above satisfies $M=P$.
\item[(ii)] For each pair of positive integers $m,n$ there is a finite
$L_{m,n}$ such that $P\le\word+L_{m,n}$ for every legal table on
$m$ rows and $n$ probes and every winning word. The constant is
independent of the weights and scores.
\item[(iii)] For every choice of data, prices, thresholds and word
as above, some order $f$ satisfies $\sum_i c_i x_i(f)\le S$.
\end{enumerate}
Moreover, if $\word<P$ for an ordinary winning word, append one
vertex joined to every old vertex with the same weight $K$. For every
integer $K\ge2(\word+1)$, the new graph satisfies
$P_{\rm new}-M_{\rm new}\ge\lfloor K/2\rfloor$, witnessed using
only one additional probe type.
\end{theorem}

\begin{proof}
Clearly (i) implies (ii). Setting all prices to one and all thresholds
to zero in (iii) gives (i), because $\sum_i N_i\le\word$ and the
ordered design attains $P$. We prove that a violation of (iii)
contradicts (ii).

\smallskip\noindent
\textit{Encoding prices.}
First suppose $r=0$. Put $T=S+1$. All orders of the old vertices cost
at least $T$ under the prices $c_i$, by integrality.
For any integer $K\ge T$ append a vertex $v$ with edge weights
$q_{iv}=Kc_i$. In the new row each old probe positive at $i$ scores
$-Kc_i$ and all remaining old probes score zero. A new probe scores
one at $v$ and zero elsewhere. A joint win at $i,v$ needs an old hit at
$i$ and at least $Kc_i+1$ new probes. Deleting the new probes preserves
all old pair comparisons. This proves legality. The old word, augmented
by $1+KS$ new probes, wins.

Every order of the enlarged graph has ordinary path cost at least
$KT$. If $v$ follows all positively priced vertices, its count includes
$K$ times at least the priced path cost of the restricted order, since
inserting $v$ can only increase old counts. If $v$ precedes all of
them, reverse the order, which preserves the ordinary total by symmetry.
In the remaining case one positively priced vertex lies on each side
of $v$. The resulting two-edge path weighs at least $K^2\ge KT$.
Thus the difference between the new order minimum and the displayed
winning length is at least
\[
                         KT-(\word+1+KS)=K-\word-1 .
\]
Letting $K$ grow contradicts (ii) with fixed numbers of vertices and
probe types. Applied directly to an ordinary counterexample with prices
one, this also gives the final assertion of the theorem.

\smallskip\noindent
\textit{Encoding thresholds.}
Now suppose there is a violation with arbitrary $r$. Again put
$T=S+1$. First append a vertex $u$ of price $T$, joined to each old
$i$ with weight $r_i$. Old probes score zero at $u$. A new probe
scores one at $u$ and $-r_i$ at each $i$. Any joint win at $i,u$
uses a new probe and more than $r_i$ old probes by the unit cap.
New probes cannot improve an old score, so all old restrictions hold.
One copy of the new probe added to the given word yields a strict
win with thresholds zero, at price $T+S$.

Every order now costs at least $2T$ with zero thresholds. If $u$ is
earlier than its positive-weight neighbors, its unit count supplies the
extra input $r_i$ to all old rows that require it. Restricting the
order to the old vertices gives old cost at least $T$ by the assumed
violation, and $u$ itself costs $T$. Otherwise the count at $u$ is at
least two and that vertex alone costs at least $2T$. Since $T+S<2T$,
the enlarged table violates (iii) with zero thresholds. The first
construction applies.
\end{proof}

The unrestricted equality $M=P$ was established in \cite{delay}.
Thus all three assertions hold. The reduction is useful here because
the two extensions preserve tests on subsets of a given word, as
we will need in Section~\ref{sec:all}.

\subsection*{The limitation of counting charges}

The lower bounds in Lemma~\ref{charges} can underestimate the
length of every winning word. To see the obstruction, take a triangle on vertices $2,3,4$
and join $0,1,5$ to the pairs $(2,3),(2,4),(3,4)$, respectively. Give
all nine edges weight two. This graph is the $3$-sun. The array
\[
 d=\begin{pmatrix}
 0&0&2&8&0&0\\
 0&0&2&0&0&0\\
 0&0&0&0&0&0\\
 0&0&2&0&0&1\\
 0&6&2&8&0&4\\
 0&0&0&1&0&0
 \end{pmatrix}
 \qquad\text{gives}\qquad
 X=(11,3,1,4,21,2).
\]
Direct substitution verifies~\eqref{activation} on orienting each edge
from smaller $X$ to larger $X$. This charges only $42$ positions.
In contrast, the order $(0,4,1,3,2,5)$ gives counts
$(1,3,21,5,1,13)$ in vertex order, totaling $44$. The matching lower
bound for arbitrary tables uses further constraints on the numbers
of positive positions needed to cover losses from specified neighbors.
We invoke the companion Lean theorem
\lean{DelaySun.unrestricted} in module \lean{DelayExact} for this
lower bound. Thus no word wins in 42 positions, and 44 suffice.
With extra positions the displayed inequalities may still hold,
since they bound the hit counts only from below.

\clearpage
\section{A winning word without a simultaneous integer split}

Consider a proposed way to prove the priced bound of
Theorem~\ref{gap} at zero thresholds. Seek nonnegative integers
$d_{ij}$, zero on the diagonal, with $X_i=1+\sum_j d_{ij}\le N_i$ and
\begin{equation}\label{floors}
 q_{ij}\le
 \left\lfloor\frac{d_{ij}}{X_j-d_{ji}}\right\rfloor+
 \left\lfloor\frac{d_{ji}}{X_i-d_{ij}}\right\rfloor
 \qquad(i\ne j).
\end{equation}
The denominator counts the input at a vertex after excluding the
charge from the opposite vertex. The companion theorem
\lean{split\_budget} in \lean{SplitOrder} proves that such a split
suffices for every nonnegative integer price vector. The following
example rules out extracting this certificate from every winning word.

\begin{proposition}\label{nosplit}
There is a legal winning word on three vertices whose positive counts
dominate a convex combination of order counts but admit no split
satisfying~\eqref{floors}.
\end{proposition}
\begin{proof}
Take vertices $C,A,B$ with $q_{CA}=4$, $q_{CB}=1$, $q_{AB}=0$.
Use four probe types with the indicated multiplicities below.
\[
\begin{array}{c|rrrr}
 &h&\ell&a&b\\ \hline
 C &1&1/16&-1/4&-1/16\\
 A &-3&0&1&0\\
 B &-1&0&0&1\\ \hline
 w &1&3&4&2
\end{array}
\qquad
 gw=(1/16,1,1)\tr,\qquad N=(4,4,2)\tr .
\]
For the pair $C,A$ consider at most five probes. If $h$ occurs,
winning at $A$ requires at least four $a$'s, leaving room only for
one $h$ and giving zero on $C$. Without $h$, even four $\ell$'s
cannot overcome one $a$. For $C,B$, a two-probe attempt must
use $b$ with $h$ or $\ell$, giving zero at $B$ or $C$, respectively.
The remaining restriction holds on singletons.

Suppose a split exists. Write $X=X_C$, $u=d_{CA}$, $v=d_{CB}$,
so $X=1+u+v\le4$. The two leaves can charge at most three and one,
respectively, and all denominators are at least one.
Thus~\eqref{floors} gives
\[
 4\le u+\left\lfloor\frac{3}{X-u}\right\rfloor,\qquad
 1\le v+\left\lfloor\frac{1}{X-v}\right\rfloor .
\]
The first inequality forces $u\ge1$, hence $X\ge2$. The second
then forces $v\ge1$. Now $X-u\ge2$ forces $u\ge3$, contradicting
$X\le4$.

Finally put $C$ first with probability $3/4$ and last with probability
$1/4$. The expected count vector is
\[
       \tfrac34(1,5,2)+\tfrac14(6,1,1)
             = (9/4,4,7/4)\le(4,4,2).
\]
For every nonnegative price vector one of these orders costs at most
the given word. Thus the example preserves the priced bound.
\end{proof}

\clearpage
\section{A sharp criterion for priced stars}\label{sec:star}

The obstruction in Proposition~\ref{nosplit} already occurs on a star.
Nevertheless the full priced conclusion of Theorem~\ref{gap} holds on
every star. The key is to charge the leaves successively and to use one
random number for all their positions in the order.

Let $C$ be the center, let $i$ run over the leaves, and write
$q_i=q_{Ci}>0$. Fix positive integer demands $b_j=1+r_j$ and integer budgets
$N_j\ge b_j$ for all vertices. Use $x_j(f)$ from Theorem~\ref{gap}
and put
\[
 c_i=\frac{N_i-b_i}{q_i},\qquad
 g_*(u)=\int_0^u\frac{dv}{b_C+\sum_{i:\,c_i<v}q_i b_i}
 \quad (u\ge0).
\]

\begin{theorem}\label{stars}
The following three conditions are equivalent.
\begin{enumerate}
\item A distribution on orders has $\mathbb E x_j(f)\le N_j$ at every vertex.
\item For every nonnegative integer price vector $\lambda$ some order
satisfies $\sum_j\lambda_j x_j(f)\le\sum_j\lambda_j N_j$.
\item $g_*(N_C)\ge1$.
\end{enumerate}
If $N_j$ counts the positions positive on row $j$ of a legal word
with score strictly above $r_j$ on every row, all three conditions hold.
\end{theorem}

\begin{proof}[Proof of the equivalence]
The first condition implies the second by averaging. Conversely, the
first says $N$ belongs to the convex hull of the order vectors plus the
nonnegative orthant. This set is closed since the hull is compact.
A strict separator for a point outside it, bounded below on the set,
has nonnegative entries. The separation inequalities on the finitely
many orders remain strict after a sufficiently small nonnegative
rational approximation. Clearing denominators contradicts condition 2.

Under any distribution let $t_i$ be the probability that $i$ follows
$C$. A leaf before $C$ contributes $q_i b_i$ to the center count.
The probability that $j$ precedes $C$ and $i$ follows it is at least
$(t_i-t_j)_+$, where $z_+=\max(z,0)$. Consequently
\[
 \mathbb E x_C=H_t(1),\qquad
 \mathbb E x_i\ge b_i+q_i H_t(t_i),\qquad
 H_t(v)=b_C v+\sum_j q_j b_j(v-t_j)_+ .
\]
Here and below the sum in $H_t$ is over leaves. Equality holds throughout
if we draw $U$ uniformly on $[0,1]$ and put $i$ after $C$ exactly when
$U\le t_i$. Within each side the order is arbitrary.

\clearpage
Since $H_t$ is strictly increasing with positive piecewise constant
slope, its inverse $G_t$ has the formula
\[
 G_t(u)=\int_0^u
 \frac{dv}{b_C+\sum_{j:\,H_t(t_j)<v}q_j b_j}.
\]
Indeed each change in slope of $H_t$ at $t_j$ occurs at $H_t(t_j)$
in the inverse, with reciprocal slopes on the adjacent intervals.
If condition 1 holds, $H_t(t_j)\le c_j$, whence $G_t\le g_*$.
Now $N_C\ge H_t(1)$ gives $g_*(N_C)\ge G_t(N_C)\ge1$.

Conversely put $a_i=\min(1,g_*(c_i))$. Reversing the same calculation
shows $g_*^{-1}(v)=H_a(v)$ for $0\le v\le1$, since replacing
$g_*(c_i)>1$ by $1$ has no effect on this interval. Thus
$H_a(a_i)\le c_i$ and condition 3 gives $H_a(1)\le N_C$.
The common uniform variable with $t=a$ realizes condition 1.
\end{proof}

\subsection*{What a winning word forces}

Expand the word into positions as in Section~\ref{sec:charging}. A
position belongs to the unique row on which it is positive, if any.
For a set $S$ of vertices excluding $j$ let $F_j(S)$ be the least
number of positions of $j$ whose gains strictly exceed $r_j$ plus all
losses at $j$ from the positions belonging to $S$. Equivalently take
the shortest qualifying prefix in decreasing order of gain. The strict
total score and the unit cap give $b_j\le F_j(S)\le N_j$.

\begin{lemma}[Prefix increments]\label{increment}
For a set $S$ of leaves and $i\notin S$ a leaf, write
$A=F_C(S)$, $B=F_i(\varnothing)$, $K=F_C(S\cup\{i\})-A$ and
$L=F_i(\{C\})-B$. Then
\[
 q_i\le\lfloor K/B\rfloor+\lfloor L/A\rfloor,\qquad
 K\ge q_i b_i(1-c_i/A)_+.
\]
\end{lemma}
\begin{proof}
Take the two prefixes of lengths $A+K$ and $B+L$. On their union
the center score exceeds the old threshold $D$ consisting of $r_C$
plus the losses from $S$, and the leaf score exceeds $r_i$.
Divide the center row by its $A$th largest gain and cap positive
entries at one. Its new score exceeds $A-1$. Indeed the first $A-1$
original gains sum to at most $D$, and all later gains fit under
the cap after division. Applying the same procedure with the $B$th
gain on the leaf gives score greater than $B-1$. Positive rescaling
and clipping preserve every prohibition.

\clearpage
Suppose the first inequality fails. Set $m=\lfloor K/B\rfloor+1$
and $n=\lfloor L/A\rfloor+1$, so $m+n\le q_i+1$.
We have two lists with counts strictly below $A+mB$ and $B+nA$
and joint scores strictly above $A-1$ and $B-1$, respectively.
Choose a largest subset using at most $m,n$ positions from the two
lists and having both scores at most one. By legality at least one
score is nonpositive.

If the center score is nonpositive, at least $A$ center positions
remain outside the subset by the score bound and unit cap. The subset
uses the full $m$ center positions, since otherwise one more could
be added. It also contains a leaf position, since the center gains
are positive. Delete the subset. The remaining counts are strictly below
$A+m(B-1)$ and $(B-1)+nA$, and the scores exceed $A-1$ and $B-2$.
In particular $B>1$ since at least $A$ center positions remain.
This reduces $B$ by one. A nonpositive leaf score similarly reduces
$A$ by one. The resulting strict descent in positive integers is
impossible. This proves the floor inequality. Using $B\ge b_i$ and
$L\le N_i-B\le q_i c_i$ gives the second inequality.
\end{proof}

\begin{proof}[Proof of the final assertion of Theorem~\ref{stars}]
Use $a_i=\min(1,g_*(c_i))$ as above and take leaves in increasing
order of $c_i$, breaking ties arbitrarily. For the already processed
set $S$, write
\[
 H_S(v)= b_Cv+\sum_{j\in S}q_j b_j(v-a_j)_+ .
\]
We claim $F_C(S)\ge H_S(1)$ throughout. Initially
$F_C(\varnothing)\ge b_C$. For the next leaf $i$, if $a_i<1$,
then $H_S(a_i)=H_a(a_i)=c_i$ since unprocessed breakpoints are
at least $a_i$. Convexity and $H_S(0)=0$ give
\[
 c_i\le a_i H_S(1)\le a_i F_C(S).
\]
Lemma~\ref{increment} therefore supplies an increment of at least
$q_i b_i(1-a_i)$, exactly the increment of $H_S(1)$. When $a_i=1$,
monotonicity suffices. At the end $N_C\ge H_a(1)$ as required.
\end{proof}

\paragraph{The same inequality on any edge.}
The floor bound used only the two rows involved. On an arbitrary graph
take adjacent $i,j$ and sets $S,T$ both avoiding $i,j$. Set
$A=F_i(S)$ and $B=F_j(T)$. Then
\begin{equation}\label{prefix-all}
 q_{ij}\le
 \left\lfloor\frac{F_i(S\cup\{j\})-A}{B}\right\rfloor+
 \left\lfloor\frac{F_j(T\cup\{i\})-B}{A}\right\rfloor .
\end{equation}
Indeed the old threshold at the second row is now $r_j$ plus the losses
from $T$. The $B$th-gain rescaling in Lemma~\ref{increment} works with
this threshold for the same reason as the $A$th-gain rescaling at
the first row. The descent is unchanged.

\clearpage
\section{Simultaneous order bounds on forests}

\begin{theorem}\label{forest}
Suppose the positive edges of $G$ form a forest. Given a legal word
with score strictly greater than $r_i$ at each vertex, there is a
distribution on orders such that
\[
 \mathbb E\, x_i(f)\le F_i(\mathcal N_i)\le N_i
 \qquad\text{at every vertex }i,
\]
where $\mathcal N_i$ is the neighbor set of $i$ and the demands in the
recursion for $x$ are $b_i=1+r_i$. In particular the priced bound in
Theorem~\ref{gap} holds for every forest.
\end{theorem}

The proof separates a local choice of probabilities, valid on every
graph, from a joint sampling argument that uses the forest hypothesis.

\begin{proof}
\textit{Choosing the edge probabilities.}
Let $\mathcal P$ be the product over edges of the intervals
$p_{ij},p_{ji}\ge0$, $p_{ij}+p_{ji}=1$. Interpret $p_{ij}$ as the
probability of $i\to j$. For $p\in\mathcal P$, order the neighbors of
each $i$ by decreasing incoming probability $p_{ji}$, resolving ties
arbitrarily. Write $\sigma$ for the collection of these local orders.
Let $S_{ij}^{\sigma}$ be the set preceding $j$ at $i$, and define
\[
 A_{ij}^{\sigma}=F_i(S_{ij}^{\sigma}),\qquad
 D_{ij}^{\sigma}=F_i(S_{ij}^{\sigma}\cup\{j\})-A_{ij}^{\sigma}.
\]
For a fixed $\sigma$ take the box $K_\sigma\subseteq\mathcal P$ of all
$p'$ satisfying
\[
 q_{ij} p'_{ij} A_{ij}^{\sigma}\le D_{ji}^{\sigma}
 \qquad\text{in both directions of each edge.}
\]
It is nonempty. The two upper bounds on $p'_{ij},p'_{ji}$ are
nonnegative and sum to at least one by~\eqref{prefix-all}.

Assign to $p$ the convex hull of the union of $K_\sigma$ over the
collections $\sigma$ compatible with $p$. These values are nonempty,
compact and convex. The graph of this correspondence is closed.
Indeed, along any convergent sequence of pairs in the graph, pass
to a subsequence on which the finite set of compatible collections
is constant. Every such collection remains compatible at the limit
by the weak ordering inequalities. The corresponding fixed convex
hull is compact. Kakutani's fixed point theorem~\cite{Kakutani} thus
gives a point $p$ in its assigned hull.

\clearpage
Write this fixed point as a convex combination of responses $p'$
with their compatible $\sigma$, and let $\overline D$ be the same
average of $D^\sigma$. Set $H_{ij}=\{k\in\mathcal N_i:p_{ki}>p_{ji}\}$.
Every $S_{ij}^{\sigma}$ contains $H_{ij}$, so
\begin{equation}\label{fixed-credit}
 q_{ij}p_{ij}F_i(H_{ij})\le\overline D_{ji},\qquad
 \sum_{k\in H_{ij}}\overline D_{ik}
     = F_i(H_{ij})-F_i(\varnothing).
\end{equation}
The equality telescopes since $H_{ij}$ is an initial segment in every
compatible order. It holds also with $H_{ij}$ replaced by $\mathcal N_i$.

\smallskip\noindent
\textit{Sampling on a tree.}
Prescribe the local law at $i$ by taking a single uniform variable on
$[0,1]$ and declaring $k\to i$ when it is less than $p_{ki}$.
These incoming events are nested. The endpoint laws agree on each
shared edge because $p_{ij}+p_{ji}=1$.

Root each component. Sample the root's local pattern, then sample
each child's pattern conditionally on the already chosen parent
edge, independently across branches. This realizes every prescribed
local law by induction from the root. Given the direction of any
edge of positive probability, the patterns on its two sides are
conditionally independent. Indeed the entire child side is generated
from that direction and fresh randomness independent of the other
side. All orientations of a forest are acyclic. Choose a topological
order, so $x_i=b_i+\sum_{k\to i}q_{ki}x_k$.

\smallskip\noindent
\textit{Bounding the conditional counts.}
For $p_{ij}>0$ we claim
$\mathbb E[x_i\mid i\to j]\le F_i(H_{ij})$.
Induct on the size of the component of $i$ after deleting $ij$.
Conditionally on $i\to j$, the probability of $k\to i$ is
$(p_{ki}-p_{ji})_+/p_{ij}\le p_{ki}$. It vanishes outside $H_{ij}$.
On $k\to i$, the count $x_k$ is determined on the $k$ side of $ki$,
which is smaller and conditionally independent of $i\to j$. Hence
\[
 \mathbb E[x_i\mid i\to j]
 \le b_i+\sum_{k\in H_{ij}} q_{ki}p_{ki} F_k(H_{ki})
 \le b_i+\sum_{k\in H_{ij}}\overline D_{ik}
 \le F_i(H_{ij}).
\]
This includes the empty-sum base case, using $b_i\le F_i(\varnothing)$.
Finally take unconditional expectations in the recursion for $x_i$.
The same estimate over all neighbors, omitting null events, gives
$\mathbb E x_i\le F_i(\mathcal N_i)$ by~\eqref{fixed-credit}.
Averaging against any nonnegative prices proves the last assertion.
\end{proof}

\paragraph{Prescribed marginal laws on cycles.}
Tighten the response boxes to
$q_{ij}p'_{ij}\le\lfloor D^\sigma_{ji}/A^\sigma_{ij}\rfloor$.
Nonemptiness follows from~\eqref{prefix-all}, and the fixed point
argument is unchanged. Put $a_{ij}=F_i(H_{ij})$. For $p_{ki}>0$
some contributing order has $D^\sigma_{ik}\ge A^\sigma_{ki}\ge a_{ki}$.
In any joint realization with the prescribed nested laws, $k\to i\to j$
requires $p_{ki}>p_{ji}$ almost surely. The entire tie group of $k$
lies in $H_{ij}$. Telescoping in that order gives
$a_{ij}\ge 1+a_{ki}$. Thus every such realization is acyclic almost surely.

On a bipartite graph a common uniform $U$ realizes the nested laws.
Direct an edge from its left endpoint $i$ to its right endpoint $j$
when $U<p_{ij}$ and the other way otherwise. The difficulty is the
expected cost. For example, in this sampling rule a three-edge path
directed right, left, right with marginal probabilities $3/4$ occurs
for $1/4<U<3/4$, with probability $1/2>(3/4)^3$. This illustrates
a correlation in the sampling rule alone. The tree argument uses the
independence of the two sides of a conditioned edge, which a common
threshold need not provide.

\clearpage
\section{One distribution on an arbitrary graph}\label{sec:all}

We can dispense with both the forest hypothesis and tests that reuse
positions. Regard the occurrences of the winning word as distinct.
Call the given finite set $X$ of positions \emph{admissible} if gains
are at most one, each position is positive on at most one row, and
for every $i\ne k$ no subset of $X$ of size at most $q_{ik}+1$ is
positive on both rows. For a word of multiplicities $w$, the tested
subsets correspond exactly to the subwords $0\le u\le w$.

\begin{theorem}[Simultaneous prefix bound]\label{allgraphs}
Let the graph be arbitrary and $X$ admissible. Suppose that each
row total strictly exceeds its nonnegative integer threshold $r_i$.
Write $M_i=F_i(\mathcal N_i)$, using the positions of $X$ before
any deletions. There is one probability law on orders such that
\[
  \mathbb E\,x_i(f)\le M_i\le N_i\qquad(i\in I).
\]
For each nonnegative integer price vector $c$, some order of positive
probability under this law satisfies
$\sum_i c_i x_i(f)\le \sum_i c_i M_i$.
\end{theorem}

\begin{proof}
\emph{Step 1. Available positions.}
We first justify applying the order bound of \cite[Sections 2--5]{delay}
with only the subset tests. In its notation the induction hypothesis
on active rows $S$ with demands $D_i\ge1$ is
\[
   g_i(Y)<g_i(X)\quad(Y\subseteq X,\ |Y|<D_i,\ i\in S),
\]
where $g_i(Y)$ denotes a row sum. The conclusion is that an order
exists with $\sum_{i\in S}D_i p_i\le |X|$, where $p_i$ counts
weighted increasing paths starting at $i$, including the singleton.
Here is the check of the weaker hypothesis in that proof.

Normalization divides each active row by its $D_i$th largest gain and
caps it at one. This preserves every subset test. Reduction deletes
positions. The source argument tests a hit of one row against a set of
distinct hits of a different row. Replacing the set by a prefix uses
distinct positions in the same list. In the transfer argument the
witness comes from a row outside the chosen pair. In the two-row
estimate the full and unpaid hits on either side are disjoint.
Appending an unused hit or exchanging two hits always gives a subset
of those lists. Each test therefore lies in the available set, with
the same size bound. The restoration step reduces the set of positions
and changes the demands. It requires no new tests. This proves the
same induction under admissibility. With unit demands it bounds the
ordinary path minimum by the length of every admissible strict win.

\emph{Step 2. Independent prices.}
The two extensions in Theorem~\ref{gap} now give
$\min_f\sum_i c_i x_i(f)\le\sum_i c_iN_i$.
Indeed, in a counterexample first adjoin the threshold vertex with
one new position. Then apply the price construction at zero thresholds,
taking $K$ larger than both the resulting length plus one and the
priced bill plus one. Give each new occurrence its own position.
In either extension deleting the new positions from a test of two old
rows preserves any strict wins. A win involving the new row needs
more positions than the enlarged pair test allows, by the same count
as before. The final admissible strict win would be shorter than
every order, contradicting Step 1.

\emph{Step 3. Exact prefix budgets.}
Discard positions with no positive row. On a position belonging to $k$,
erase the loss at each nonneighbor $i\ne k$. For an edge $ij$, any
violating subset could first be restricted to positions belonging to
$i$ or $j$ by deleting terms nonpositive on both. On these positions
neither of the two scores changed. For a nonedge only singletons are
tested. Admissibility therefore persists.

Keep the $M_i$ largest hits of each row $i$. Their sum exceeds $r_i$
plus all original losses from neighbors, so the union of the retained
positions still wins above every threshold. It is admissible and has
exactly $M_i$ hits at $i$. Apply Step 2 to this one trimmed instance
for every choice of prices.

\emph{Step 4. One law.}
The set $\operatorname{conv}\{x(f)\}_f+\RR_{\ge0}^{I}$ is closed,
since the convex hull is compact. If $M$ lay outside, strict separation
would give a vector $c$ with $c\cdot M<\min_f c\cdot x(f)$.
The orthant forces $c\ge0$. The strict inequalities are finite,
so we may take rational nonnegative coordinates and clear denominators.
This contradicts Step 3. A convex combination below $M$ gives the
law. Averaging against each price vector gives the last assertion.
\end{proof}

The distribution need not realize the particular edge marginals
used in the forest construction. An order chosen from its support
may depend on prices. The result gives a simultaneous guarantee in
expectation.

\clearpage
\section{Formal statements and scope}

The original modules use \lean{TetraStereo/Replication}. Two results
clarify the units. For an integer target $t\ge0$, the least length giving
at least $t$ on every row is $tP$, even with unequal gains. Indeed
normalizing a nonempty word of length $n$ gives $t/n\le1/P$.
Repeat the ordered word $t$ times, taking the empty word for zero.
For a pentagon with consecutive weights $2,5,3,4,3$, the strict
minimum is $5+17+6=28$ by Corollary~\ref{odd}. The order
$E,C,A,B,D$ gives counts $(4,14,1,8,1)$ in alphabetical order.

\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.30\linewidth}>{\raggedright\arraybackslash}p{.25\linewidth}>{\raggedright\arraybackslash}p{.36\linewidth}@{}}
\toprule
Result & Lean module & Declaration\\
\midrule
Theorem~\ref{main} & \lean{GraphMargin} &
 \lean{graph\_margin}, \lean{graph\_mixture}, \lean{graph\_delay}\\
Absolute target & \lean{GraphExtrema} & \lean{graph\_extrema}\\
Pentagon & \lean{GraphPentagon} & \lean{example\_value}\\
Orientation bound & \lean{GraphNormal} & \lean{supplied\_normal}\\
Lemma~\ref{charges} & \lean{DelayTriangleActive} & \lean{activation\_rows}\\
Theorem~\ref{cut} & \lean{SplitBound} &
 \lean{delay\_cut\_bound}, \lean{delay\_cut\_packing}\\
Corollary~\ref{odd} & \lean{SplitExact} & \lean{odd\_cycle\_delay}\\
Lemma~\ref{potential} and Theorem~\ref{clique} & \lean{SplitDense}, \lean{SplitHeavy} &
 \lean{delay\_potential}, \lean{delay\_dense}, \lean{heavy\_edge\_delay}\\
Theorem~\ref{criterion} & \lean{DelayTrade} & \lean{unrestricted\_iff}\\
Theorem~\ref{gap} & \lean{SplitDichotomy} &
 \lean{order\_iff\_bounded}, \lean{order\_iff\_priced}, \lean{cone\_amplification}\\
\bottomrule
\end{tabular}
\end{center}

The table gives original development names. Eight Lean 4.37.1 projects
compare 71 declarations with separate replay of their proof modules.
They include the star, forest and split results. The subset version of the
order and price bounds is in \lean{OnceRoom} and \lean{OncePrice}.
Theorem~\ref{allgraphs} is \lean{general\_win} in \lean{General}.
The unrestricted equality has a separate proof archive \cite{delay}.

\paragraph{Contributions.}
Michael J Reale directed the research. ChatGPT Astra, an AI system,
contributed to the mathematical arguments, Lean formalization and
preparation of the manuscript.

\end{document}